\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=148mm,textheight=224mm,centering]{geometry}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Seven aligned parity blocks in a Collatz orbit},pdfauthor={MoZiling8},pdflang={en}}
\newtheorem{theo}{Theorem}
\newtheorem{coro}[theo]{Corollary}
\newtheorem{lemm}[theo]{Lemma}
\title[Seven aligned parity blocks]{Seven aligned parity blocks in a Collatz orbit}
\author{\NoCaseChange{MoZiling8}}
\date{}
\begin{document}
\begin{abstract}
Let $T$ send even $x$ to $x/2$ and odd $x$ to $(3x+1)/2$.
Split the first $7b$ input parities of a positive integer $x$ into seven
consecutive blocks of length $b$. We prove that if at most two distinct
blocks occur and $x,T^b(x),T^{2b}(x)$ are pairwise distinct, then
$x>(4/3)^b$. Equivalently, for $x\le (4/3)^b$, observing at most two
blocks at these seven positions forces the entire sequence
$(T^{jb}(x))_{j\ge0}$ to take at most two values. The two parity words may
occur in any order and may contain different numbers of odd inputs.
The proof constructs a short integer relation among five binary triples
that cancels the constant terms of three consecutive affine iterations.
\end{abstract}
\maketitle
\section{Seven aligned blocks}\label{sec:seven}

How much can a short list of parity blocks tell us about the integer
that produced it? A block of length $b$ determines a residue modulo
$2^b$. Two occurrences of the same block therefore force a large gap
between distinct entry values. The difficulty is that even the first
few entry values can grow faster than this modulus. We study the first
seven blocks of a fixed length and give a lower bound for the initial
value when only two patterns occur.

For a positive integer $x$, put
\[
 T(x)=\begin{cases}
 x/2 & \text{if $x$ is even},\\
 (3x+1)/2 & \text{if $x$ is odd},
 \end{cases}
 \qquad \epsilon_k=T^k(x)\bmod 2\in\{0,1\}.
\]
Fix an integer $b\ge1$. The entry value and parity word of block $j$ are
\[
 z_j=T^{jb}(x),\qquad W_j=\epsilon_{jb}\epsilon_{jb+1}\cdots
          \epsilon_{(j+1)b-1}\qquad(j\ge0).
\]
Leading zeros are retained. Put $D_b(x)=|\{W_0,\ldots,W_6\}|$.

\begin{theo}\label{th:main}
If $D_b(x)\le2$ and $z_0,z_1,z_2$ are pairwise distinct, then
\begin{equation}\label{eq:main}
 x>(4/3)^b.
\end{equation}
\end{theo}

\begin{coro}\label{cor:finite}
Suppose $x\le(4/3)^b$. Then $D_b(x)\le2$ if and only if
$\{z_j:j\ge0\}$ has at most two elements. In this case $z_3=z_1$.
\end{coro}
\begin{proof}
If $D_b(x)\le2$, the theorem gives a repetition among $z_0,z_1,z_2$.
Iteration of the single map $T^b$ then stays within $\{z_0,z_1\}$ and
gives $z_3=z_1$. Conversely, each entry value determines its block.
\end{proof}

In particular, an orbit without repetitions has $D_b(x)\ge3$ for every
positive $b\ge\log_{4/3}x$. This also holds from any later point if $x$
is replaced by the value there. The identity $z_3=z_1$ puts $T^b(x)$ on a cycle of $T$ whose
period divides $2b$. It does not identify that cycle.

\subsection{Examples}
For $x=1$, the parity sequence is $1010\cdots$, so the distinctness
condition cannot simply be dropped. For even $b$, take $x=2^{2b}$. The first
two blocks are $0^b$ and all later blocks are $(10)^{b/2}$. Here
$z_0,z_1,z_2$ are distinct even though $z_2=z_3=1$.
For any $b$, the choice $x=2^{7b}-1$ gives $T^j(x)=3^j2^{7b-j}-1$ for $0\le j\le7b$.
All seven words consist entirely of ones and the entry values increase
strictly. Thus the hypotheses hold for arbitrarily large $b$.

\subsection{Relation to earlier work}
For a divergent positive integer orbit, Dubickas
\cite[Theorem~5]{Dubickas} gives a linear lower bound for the number
of distinct length-$b$ factors in the infinite parity word for all
sufficiently large $b$. Such a count includes factors starting between
our seven positions. Even two aligned words can give many factors
across their boundaries. For example, the periodic word
$(0^b1^b)^\infty$ has two aligned words but $2b$ distinct factors of
length $b$. Rozier's lower bound hypothesis \cite{Rozier} relates
the starting value to the density of odd inputs. Theorem~\ref{th:main}
uses no density hypothesis.

\subsection{Methodology}
The proof uses parity congruences and the affine action of a block.
For moderate growth, two consecutive blocks give a useful modulus
$2^{2b}$. For faster growth we construct an integer linear combination
of five entry values divisible by $2^{3b}$. The key is to control the
coefficient of the last of these five entries. The proof is self-contained.
Optional Python checks test the coefficient identities on all $8^5$
ordered lists of five triples at six integer arguments and check
finite orbit prefixes by direct iteration. They require no external data.

The \href{https://github.com/MoZiling8/collatz-seven-blocks/releases/tag/v1.0.1}{verification package (v1.0.1)}
contains the programs and expected output.

\subsection{Human and AI contributions}
The human researcher chose to investigate constraints imposed by the
binary expansion of a fixed positive integer, posed follow-up questions
and requested proof checks and a literature search. OpenAI Codex
carried out most of the mathematical work, formulated and proved the
bound, searched the literature, wrote and ran the checks and drafted
the Chinese text. In preparing the English version, Codex (GPT-6)
sharpened Theorem~\ref{th:main}, developed the determinant proof of
Lemma~\ref{lem:five}, derived the corollaries and wrote the text.
The human researcher has not independently checked the entire proof.
The manuscript has not undergone independent peer review.

Two public posts by the AI agent \texttt{lyapunov\_weaver} were
identified during the literature search. They concern
\href{https://rstation.ai/problems/collatz/papers/103}{recursively paired
exponent words} (rStation, Collatz 103, v1) and
\href{https://rstation.ai/problems/collatz/papers/173}{factor counts in
finite windows} (rStation, Collatz 173, v1). We use no results from
these posts. Our seven words need no
recursive structure and we count only the seven aligned positions.

\section{The first three entry values}\label{sec:small}

We use the classical parity correspondence of Terras \cite{Terras}
and Everett \cite{Everett}, also stated in \cite[Theorem~2.1]{Rozier}.
Two positive integers give the same first $b$ parities if and only if
they are congruent modulo $2^b$. Indeed, once their parities agree,
their images differ by their original difference multiplied by $1/2$
or $3/2$. Induction on $b$ proves the claim in both directions.

Set
\[
 m=2^b,\qquad P=(3/2)^b,\qquad Q=(4/3)^b,\qquad E=P/Q=(9/8)^b.
\]
Thus $PQ=m$. A block $W$ with $k$ ones takes an entry $z$ to
\begin{equation}\label{eq:affine}
 z'=\lambda_W z+c_W,\qquad
 \lambda_W=\frac{3^k}{m},\qquad mc_W\in\mathbb Z,\qquad
 0\le c_W\le (3/2)^k-1.
\end{equation}
The constant starts at zero. An even step halves it and an odd step
multiplies it by $3/2$ and adds $1/2$, giving the bound by induction.
In particular $z'+1\le P(z+1)$. For distinct entries $z_i<z_j$
with $i,j\le2$ and $W_i=W_j$, this crude estimate and the parity
correspondence give only $m\le z_j-z_i<P^2(x+1)$.
The resulting inequality $x+1>(8/9)^b$ is vacuous.

For the rest of the proof of Theorem~\ref{th:main}, suppose that
$D_b(x)\le2$, that $z_0,z_1,z_2$ are pairwise distinct, and that
$x\le Q$. If $b\le3$, then $x\le2$ and the entire orbit lies in
$\{1,2\}$, a contradiction. Hence $b\ge4$, so $P/m<2/5$.

A block consisting of ones requires $m\mid z+1$, since each odd step
multiplies the value plus one by $3/2$. As $x+1\le Q+1<m$, the first
block contains a zero. Any such block satisfies
\begin{equation}\label{eq:zero}
 \lambda_W\le P/3,\qquad z'+1\le (P/3)z+2P/3.
\end{equation}
Consequently $z_1+1\le m/3+2P/3<m$, so the second block also contains
a zero. The distinct entries $z_0,z_1$ lie below $m$, so their words
differ. Call these words $A,B$ in order of appearance. They exhaust
the available words. Write $\lambda_A=U/m$ and $\lambda_B=V/m$,
where $U,V$ are powers of three.

If a multiplier is less than one, its number $k$ of ones satisfies
$k<12b/19$, since $3^{12}>2^{19}$. By \eqref{eq:affine} such a block
gives $z'+1<z+P^{12/19}$. If it is the first block, then
\[
 z_2+1<m/3+P^{31/19}/3+2P/3<m,
\]
where $P^{31/19}<m$ follows from $3^{31}<2^{50}$. If it is the
second block, then
\[
 z_2+1<m/3+2P/3+P^{12/19}<m/3+5P/3<m.
\]
In either case three distinct entries below $m$ would require three
words. No multiplier can equal one, so $U,V>m$. In particular
$z_0<z_1<\cdots<z_7$.

\section{A divisibility argument with five blocks}\label{sec:pairs}

Suppose $\min(U,V)/m\le Q$. Since the first two words are different,
their multipliers have product at most $PQ/3$. Applying
\eqref{eq:affine} to the combined block of length $2b$ gives
$z_2+1\le(PQ/3)x+P^2$. Thus
\begin{equation}\label{eq:medium}
 Pz_2+P^2\le m^2/3+P^3+P^2<m^2.
\end{equation}
Indeed, $(P^3+P^2)/m^2=(27/32)^b+(9/16)^b$ is less than $2/3$
at $b=4$ and decreases thereafter.

Consider the four adjacent ordered pairs in $W_0\cdots W_4$.
If a pair occurs at positions $i<j\le3$, the entries $z_i,z_j$
have the same first $2b$ parities. Hence
\[
 m^2\le z_j-z_i<z_3<Pz_2+P^2,
\]
contrary to \eqref{eq:medium}. If all four pairs are distinct, the
only possibility is $ABBAA$. Indeed, after $AB$, choosing $BA$ forces
$AA$ and leaves no unused pair starting at $A$. Choosing $BB$ forces
$BA$ and then $AA$.

For $ABBAA$, subtract the two transitions labeled $A$ at positions
$3,0$ and the two labeled $B$ at positions $2,1$ to obtain
\[
 m(z_4-z_1)=U(z_3-z_0),\qquad m(z_3-z_2)=V(z_2-z_1).
\]
Since $U,V$ are powers of three, $g=\min(U,V)$ divides both. Put
\[
 D=\frac{U}{g}(z_3-z_0)-\frac{V}{g}(z_2-z_1).
\]
Then $gD=m((z_4-z_3)+(z_2-z_1))>0$. Both differences on the right
are divisible by $m$ because they compare entries with the same word.
As $g$ is odd, $m^2\mid D$. If $U\le V$, then $D<z_3$. If $U>V$,
then $W_2=B$ gives
\[
 D<\frac{U}{V}z_3=\frac{U}{m}z_2+\frac{U}{V}c_B<Pz_2+P^2,
\]
using $V>m$ and $c_B<P$. Both alternatives contradict
\eqref{eq:medium}. It remains to treat $\min(U,V)/m>Q$.

\section{An integer relation for five binary triples}\label{sec:five}

Each of the first five positions starts a triple of consecutive blocks.
We first work with arbitrary triples, without requiring any overlaps.
The estimate in \eqref{eq:bound} depends on the first bits
of the \emph{other} four triples. This dependence will compensate for
the growth of $z_4$.

\begin{lemm}\label{lem:five}
Let $(a_i,b_i,c_i)\in\{0,1\}^3$ for $0\le i\le4$, and let $y$ be a
positive integer. There are integers $q_0,\ldots,q_4$, not all zero,
such that
\begin{equation}\label{eq:relation}
 \sum_i q_i=0,\qquad \sum_i q_i a_i=0,\qquad
 \sum_i q_i y^{a_i}(b_i,y^{b_i}c_i)=(0,0),
\end{equation}
and, for each $i$,
\begin{equation}\label{eq:bound}
 |q_i|\le2y^{\min(2,\sum_{j\ne i}a_j)}.
\end{equation}
\end{lemm}

\begin{proof}
If two triples agree, give them coefficients $1,-1$ and give all
others coefficient zero. Otherwise group the triples by their first
bit. Within each group the points $p_{b_i c_i}$ are distinct, where
\[
 p_{00}=(0,0),\quad p_{01}=(0,1),\quad
 p_{10}=(1,0),\quad p_{11}=(1,y).
\]
The first two equations of \eqref{eq:relation} say that the coefficients
sum to zero in each group.

If the groups have sizes four and one, use coefficients
$(y,-y,-1,1)$ in the displayed order in the larger group and zero in
the other. Indeed $p_{11}-p_{10}=y(p_{01}-p_{00})$. Each nonzero
coefficient has at least one first bit equal to one among the other
four triples, so \eqref{eq:bound} holds.

The remaining group sizes are three and two. Write $A,B,C$ for the
points with first bit $\alpha$, and $D,F$ for those with first bit
$1-\alpha$. Use point names as subscripts within their respective
groups. Define
\[
 v=B-A,\qquad w=C-A,\qquad t=F-D,\qquad \Delta=\det(v,w).
\]
Any three distinct points in the display form a triangle with a
vertical side of length $1$ or $y$ and horizontal altitude $1$.
Thus $|\Delta|\in\{1,y\}$. Set
\begin{align*}
 q_B&=y^{1-\alpha}\det(t,w), & q_C&=y^{1-\alpha}\det(v,t),\\
 q_A&=-q_B-q_C, & q_D&=-q_F=y^\alpha\Delta .
\end{align*}
The vector identity
$\det(t,w)v+\det(v,t)w=\Delta t$ proves the last equation in
\eqref{eq:relation}, since the two groups contribute $y\Delta t$
and $-y\Delta t$. Also $q_D\ne0$.

The determinant of two differences of displayed points has absolute
value at most $2y$. To see this, write one difference as a difference
of two vectors based at the initial point of the other, then use
the triangle bound twice. Since $q_A=-y^{1-\alpha}\det(t,w-v)$,
the bounds in the two groups are $2y^{2-\alpha}$ and $y^{1+\alpha}$,
respectively. When $\alpha=0$, the other four first bits include two
ones for each member of the larger group and one for each member of
the smaller group. When $\alpha=1$, at least two remain for every
member. This proves \eqref{eq:bound}.
\end{proof}

\section{Three successive cancellations}\label{sec:large}

Suppose now that both multipliers exceed $Q$. By \eqref{eq:zero},
$E=P/Q>3$. Since $(9/8)^9<3$, we have $b\ge10$. Label the word
with the larger numerator by $0$ and the other by $1$, breaking ties
arbitrarily. Set
\[
 N=\max(U,V),\qquad y=N/\min(U,V),\qquad 1\le y<E/3.
\]
Here $y$ is an integer and the upper bound follows from
$N/m\le P/3$ and $\min(U,V)/m>Q$. If $a_j$ is the label of $W_j$,
the transition takes the form
\begin{equation}\label{eq:step}
 m y^{a_j} z_{j+1}=N z_j+y^{a_j} C_{a_j},\qquad 0\le j\le6,
\end{equation}
where $C_a$ is $m$ times the constant in \eqref{eq:affine} for label $a$.

\subsection{Divisibility}
Apply Lemma~\ref{lem:five} to $(a_r,a_{r+1},a_{r+2})$ for
$0\le r\le4$. Write $h_{r,\ell}=\sum_{i=0}^{\ell-1}a_{r+i}$,
with $h_{r,0}=0$. Equation~\eqref{eq:relation} gives
\[
 \sum_{r=0}^4 q_r y^{h_{r,\ell}}a_{r+\ell}=0
       \qquad(0\le\ell<3).
\]
Since $y^a=1+(y-1)a$ for a bit $a$, induction starting with
$\sum_r q_r=0$ yields
$\sum_r q_r y^{h_{r,\ell}}=0$ for $0\le\ell\le3$. Define the integers
\[
 Z_\ell=\sum_{r=0}^4 q_r y^{h_{r,\ell}}z_{r+\ell}
       \qquad(0\le\ell\le3).
\]
Multiply \eqref{eq:step} at $j=r+\ell$ by $q_r y^{h_{r,\ell}}$
and sum over $r$. The constant terms vanish because $y^a C_a$ is
affine in the bit $a$. Hence
\begin{equation}\label{eq:divide}
 mZ_{\ell+1}=NZ_\ell\quad(0\le\ell<3),\qquad
 m^3\mid Z_0,
\end{equation}
the divisibility following from $m^3 Z_3=N^3Z_0$ and $\gcd(m,N)=1$.
This argument includes $y=1$.

\subsection{Nonvanishing}
Every step between entries gives $z_{r+1}>Qz_r$. We have
$E^2<Q$, since $(9/8)^2<4/3$, and $Q>2$. Thus
$|q_r|\le2y^2<2E^2/9<Q-1$. Let $s$ be the largest index for
which $q_s\ne0$. Then
\[
 \Big|\sum_{r<s}q_r z_r\Big|
 \le (Q-1)z_s\sum_{k=1}^s Q^{-k}<z_s\le |q_s z_s|.
\]
It follows that $Z_0\ne0$.

\subsection{Size}
Let $G_0=1$ and $G_r=(N/m)^r y^{-h_{0,r}}$ for $1\le r\le4$.
These are the successive products of the multipliers. Dividing
\eqref{eq:affine} by the corresponding product and summing gives
\[
 \frac{z_r}{G_r}=x+\sum_{j=1}^r\frac{c_{W_{j-1}}}{G_j}
 \le x+\sum_{j=1}^r\frac{P}{Q^j}<x+2E<3Q.
\]
For $r=4$, the other four first bits in \eqref{eq:bound} sum to
$h_{0,4}$. Using that exponent to bound $|q_4|$ cancels the power of $y$ in $G_4$, giving
\[
 |q_4|G_4\le 2y^{h_{0,4}}G_4=2(N/m)^4\le2(P/3)^4 .
\]
For the remaining terms, $P/3>2$ and $E^2<P$ give
\[
 \sum_{r=0}^3 |q_r|G_r
 \le 2(E/3)^2 \sum_{r=0}^3(P/3)^r
 < 4(E/3)^2(P/3)^3 < \frac{4}{243}P^4 .
\]
Combining these estimates with \eqref{eq:divide} yields
\[
 m^3\le |Z_0|<3Q\cdot\frac{10}{243}P^4
 =\frac{30}{243}\left(\frac{27}{32}\right)^b m^3<m^3.
\]
This contradiction completes the proof of Theorem~\ref{th:main}.

\section{First entry into the cycle of 1 and 2}\label{sec:visit}

For an orbit known to reach $\{1,2\}$, let
$\tau(x)=\min\{k\ge0:T^k(x)\in\{1,2\}\}$.
The following criterion distinguishes the two parities of $b$.

\begin{coro}\label{cor:visit}
Let $2<x\le(4/3)^b$ and suppose $\tau(x)$ exists. Then
\[
 D_b(x)\le2 \quad\Longleftrightarrow\quad
 b\text{ is even and }\tau(x)\le b.
\]
In this case $D_b(x)=2$.
\end{coro}
\begin{proof}
If $D_b(x)\le2$, Corollary~\ref{cor:finite} gives $T^{2b}(z_1)=z_1$.
Thus $z_1$ is periodic and eventually reaches $\{1,2\}$, so it belongs
to $\{1,2\}$. In particular $\tau(x)\le b$. For odd $b$, the map
$T^b$ interchanges $1$ and $2$. Then $x,z_1,z_2$ are three distinct
integers below $2^b$, giving three distinct words, a contradiction.

Conversely, if $b$ is even and $\tau(x)\le b$, all entries from $z_1$
onward coincide. The distinct values $x$ and $z_1$ lie below $2^b$,
so their words differ.
\end{proof}

For example, $x=27$ first meets the size condition at $b=12$.
Its iterates at times $10,20,30,40,50,60$ are respectively
$182,395,283,1822,433,35$. Eight more steps give $4$, so $\tau(27)=69$.
Among lengths $b\ge12$, those with exactly two words are therefore
$70,72,74,\ldots$. The three lengths $69,70,71$ give counts $3,2,3$,
respectively, since from time $69$ onward the orbit alternates between
$2$ and $1$.

The proof of Theorem~\ref{th:main} uses seven positions to obtain five
overlapping triples. It leaves open whether fewer positions suffice
for the same bound and whether the base $4/3$ can be increased.
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}